\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Generic Blow-Up of the Semilinear Heat Equation Happens at a Single Point, in Every Dimension and for Every Power},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\X}{\mathcal X}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\dy}{\,d\mu}

\newcommand{\dt}{\,dt}
\newcommand{\dx}{\,dx}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Id}{\mathrm{Id}}

\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Generic blow-up of the semilinear heat equation]{Generic Blow-Up of the Semilinear Heat Equation Happens at a Single Point, in Every Dimension and for Every Power}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25737038}{December 29, 2026, 03:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VKDNG.JBQXS}{mathpreprints.org/VKDNG.JBQXS}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For the heat equation $u_t=\Delta u+|u|^{p-1}u$ on $\mathbb{R}^n$ we prove that generic finite-time blow-up happens at a single point, at the type~I rate, with the same leading profile and first logarithmic correction after a choice of sign, in every dimension $n\ge1$ and for every power $p>1$, including all Sobolev-supercritical powers. The initial data are real continuous functions of either sign that vanish at infinity, with the uniform norm. The data with this behavior form an open set, this set is dense in the set of all data whose solutions blow up in finite time, and the remaining blowing-up data are Haar null. After the choice of sign, the solutions in the open set stay bounded below, and in self-similar variables at the blow-up center they approach a constant in Gaussian $H^1$, with an explicit quadratic correction of size $1/|\log(T-t)|$, where $T$ is the blow-up time. The proof adds a multiple $\lambda g$ of one fixed positive function $g$ to the data and estimates both the solution and its derivative in $\lambda$. For each initial datum, and for almost every $\lambda$ for which the perturbed solution blows up in finite time, the blow-up is of type~I and the limiting profile at every blow-up point is constant. We then compare pairs of solutions, each centered at its own singularities. This gives lower bounds on the codimension, along finite-dimensional slices in countably many charts, of the type~I data with several singularities of constant limiting profile or with a degenerate one. For the degenerate ones the additional conditions come from the quadratic Hermite modes.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VKDNG.JBQXS}{mathpreprints.org/VKDNG.JBQXS} and \href{https://github.com/david44hello/paper_generic_single_point_blowup/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 03:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25737038}{doi:10.5281/zenodo.25737038} (latest \href{https://doi.org/10.5281/zenodo.25737037}{25737037}) \textperiodcentered{} \href{https://github.com/david44hello/paper_generic_single_point_blowup/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_generic_single_point_blowup/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

Solutions of the heat equation with a power source, $u_t=\Delta u+|u|^{p-1}u$, can become infinite in finite time. What does a typical blow-up look like? For nonnegative, compactly supported data on the line, Herrero and Vel\'azquez \cite{HV} proved in 1992 that generically it happens at a single point and with one leading profile. We prove this in every dimension and for every power $p>1$, for data of either sign. For some powers there are also solutions of type~II, for which the ratio to the self-similar rate $(T-t)^{-1/(p-1)}$ is unbounded as $t$ approaches the blow-up time $T$ (see \cite[Section~1]{WWW} and the references there). We show that they are exceptional: the data that blow up in any other way than the generic one are nowhere dense and Haar null.

Fix $p>1$ and an integer $n\ge1$. Let $\X=C_0(\R^n;\R)$ with
the uniform norm, and write $T(f)\in(0,\infty]$ for the maximal
time of the bounded solution of
\begin{equation}\label{heat}
 u_t=\Delta u+F(u),\qquad F(u)=|u|^{p-1}u,\qquad u(\cdot,0)=f\in\X .
\end{equation}
Here boundedness is required up to each earlier time. Write
$\B=\{f:T(f)<\infty\}$. At a finite maximal time $T$, a blow-up
point is a point $a$ with $|u(x_j,t_j)|\to\infty$ along some
$(x_j,t_j)\to(a,T)$, $t_j<T$. Blow-up is of type I if
\[
 \sup_{0<t<T}(T-t)^\beta\|u(t)\|_\infty<\infty,\qquad
 \beta=1/(p-1).
\]
Use the variables and Gaussian probability measure
\begin{equation}\label{similarity}
 s=-\log(T-t),\qquad
 w_a(y,s)=(T-t)^\beta u(a+\sqrt{T-t}\,y,t),\qquad
 d\mu=(4\pi)^{-n/2}e^{-|y|^2/4}\,dy.
\end{equation}
Here $H^1(\mu)$ is the space of functions that lie in $L^2(\mu)$ together
with their first derivatives. Put $\kappa=\beta^\beta$. We call a blow-up point $a$ of a type I solution
\emph{flat} when $w_a$ tends locally uniformly to $\kappa$ or
$-\kappa$ as $s\to\infty$. For a symmetric matrix $B$ write
$h_B(y)=y^\top B y-2\tr B$.
A subset of $\X$ is called Haar null \cite{C}, or shy \cite{HSY}, if it lies
in a Borel set all of whose translates have measure zero for one
Borel probability measure on $\X$.

\begin{theorem}\label{main}
Let $\G$ consist of the data in $\B$ with type I blow-up at exactly
one point $a$, for which there is a sign $\sigma\in\{-1,1\}$ such
that $\sigma u$ is bounded below up to $T$ and, as $s\to\infty$,
\begin{equation}\label{full}
 \sigma w_a=\kappa-\frac{\kappa}{4ps}(|y|^2-2n)+o(1/s)
       \quad\text{in } H^1(\mu).
\end{equation}
Then $\G$ is open in $\X$ and dense in $\B$. Moreover
$\B\setminus\G$ is Haar null in $\X$. More explicitly, for any
$\eps>0$ there is a probability measure with compact support in
the ball of radius $\eps$ about zero such that, for every $f\in\X$,
almost every perturbation $v$ for this measure has
$f+v\notin\B\setminus\G$.
\end{theorem}

Since $\G$ is open in $\X$ and dense in $\B$, the set $\B\setminus\G$ is
nowhere dense in $\X$. The density assertion concerns the relative topology, even at
points of $\B\cap\partial\B$. The probability assertion does not
condition on the perturbed solution blowing up.

Herrero and Vel\'azquez \cite[Theorem, p.~385]{HV} proved generic
one-point behavior in dimension one for nonnegative, compactly
supported data, and they remark that sufficiently fast decay of the
data is enough \cite[p.~386]{HV}. In this one-dimensional class they
give additional control of the perturbation, which stays in the class,
and of the new center, which stays near a prescribed original blow-up
point. Mahmoudi, Nouaili and Zaag \cite[p.~3]{MNZ} report that Herrero
and Vel\'azquez had announced higher-dimensional genericity of this
profile but had not published a proof at the time.
For the supercritical radial problem Matano and Merle \cite{MM} proved
type I behavior outside a finite exceptional set of amplitudes
above threshold under their hypotheses, as reviewed in
\cite[Remark 2.1, (f2)]{Harada}. For general powers,
Harada \cite[Theorem 2]{Harada} proves stability of nondegenerate
ODE blow-up. We use this stability and the energy gap of Wang,
Wei and Wu \cite[Theorems 1.3 and 2.6]{WWW} in the openness
argument. The density and measure arguments do not use these two results.

Two facts underlie the proof. First, one fixed perturbation direction
suffices to remove nonflat and type II singularities almost everywhere
on each parameter line. Second, on the remaining set, a comparison
in similarity variables detects independent constraints from all the
quadratic modes in the null directions of the profile. We state the
second conclusion quantitatively.

\begin{theorem}\label{dimension}
At a flat point of a type I solution, after choosing the local sign, as $s\to\infty$,
\begin{equation}\label{rank}
 \sigma w_a=\kappa-\frac{\kappa}{4ps}h_P+o(1/s)
      \quad\text{in }H^1(\mu)\cap L^8(\mu)
\end{equation}
for an orthogonal projection $P$, possibly zero. We call $d=\dim\ker P$ the
nullity of the flat point.
Fix an integer $k\ge1$ and $d_1,\ldots,d_k\in\{0,\ldots,n\}$. Consider the type I data with
at least $k$ distinct flat points at their first blow-up time having the
nullities $d_1,\ldots,d_k$. They are covered by countably many closed sets, called charts, of the form
\begin{equation}\label{image}
 \{x'+\Lambda(x',b): x'\in X',\ b\in K\},\qquad
 \X=X'\oplus E,\qquad K\subset\R^{kn+1}\ \text{a compact box},
\end{equation}
where $X'$ is a closed subspace, $\Lambda:X'\times K\to E$ is Lipschitz, and
\[
 m:=\dim E=k(n+1)+\sum_{i=1}^k d_i(d_i+1)/2 .
\]
The splitting may vary from chart to chart. The intersection of a chart
with any translate of $E$ has Hausdorff dimension at most $kn+1$.
The resulting lower bound on the codimension along these
finite-dimensional slices is $m-(kn+1)=k-1+\sum_i d_i(d_i+1)/2$.
\end{theorem}

Before the Lipschitz extension in Section~\ref{pullback},
$b=(a_1,\ldots,a_k,T)$ records the centers and the blow-up time.
The charts can overlap, and points added by the extension need not be
data with blow-up.
No separation is imposed between the first singular time and any
hypothetical later singularities. We only use the evolution before
the first singular time.

Several steps have predecessors. The similarity variables and the
energy are those of Giga and Kohn \cite{GK}. Quadratic profiles were
studied by Filippas and Kohn \cite{FK} and by Vel\'azquez \cite{V};
Section~\ref{quadratic} derives the form that we need. Herrero and
Vel\'azquez \cite[Section~5.1, Lemma~5.2 and Proposition~5.1]{HV}
already perturbed the data through the density of the range of the
linearized flow, which they obtained from the adjoint equation and
backward uniqueness; Lemma~\ref{range} is our version of this step. The
positivity argument that excludes nonconstant limits in
Proposition~\ref{flat} can be compared with the positive derivative and
spectral tests in \cite[Propositions~5.1 and~8.4]{WWW}. We combine a
perturbation along one fixed positive direction for signed data, an
upper bound on the rescaled parameter derivative at parameters
satisfying the lifetime slope condition \eqref{slope}, and a comparison
in Gaussian space of solutions centered at different points and times.
This carries the generic picture of \cite{HV} from nonnegative data on
the line to data of either sign in every dimension.

\section{Preliminaries and confinement}\label{prelim}

We recall the elementary solution properties in use. The heat
integral equation is a contraction on a short interval in
$C([0,t_0];\X)$ on bounded balls, by local Lipschitz continuity
of $F$. This gives continuation while the norm stays bounded,
lower semicontinuity of $T$, and continuous dependence on every
compact interval before $T$. The solution map at fixed time is
$C^1$ there, since $F'$ is uniformly continuous on bounded
intervals and the differentiated integral equation is linear
with bounded potential. The same statements with positive time
and spatial derivatives as needed below follow from the heat
kernel and local parabolic estimates. In particular $u$, $\nabla u$
and $u_t$ are bounded and continuous in space and time on closed
positive time strips before $T$. On such strips $\nabla u$ depends
continuously on $f$ by the integrable first-derivative kernel,
and $u_t$ does also, by moving one spatial derivative onto
$F(u)$ in the formula for $\Delta u$. Comparison follows from
the linear equation for differences.

For a terminal time $S\le T$, $S<\infty$, use \eqref{similarity}
with $S$ in place of $T$ at any center. Write $w$ for the resulting
function and $A=\Delta-y\cdot\nabla/2$, self-adjoint in Gaussian
space. The equation and energy identities are
\begin{align}
 w_s&=Aw-\beta w+F(w),\label{rescaled}\\
 \E(w)&=\int\left(\tfrac12|\nabla w|^2+\tfrac\beta2 w^2
                     -\tfrac1{p+1}|w|^{p+1}\right)\dy,\qquad
 \E'=-\int |w_s|^2\dy,\label{energy}\\
 Y&=\int w^2\dy,\qquad
 Y'=-4\E+\frac{2(p-1)}{p+1}\int |w|^{p+1}\dy .\label{Y}
\end{align}
Integration by parts is justified on compact positive time strips
by the Gaussian weight and the derivative bounds. At each such time
\begin{equation}\label{energybound}
 \E\ge0,\qquad Y\le C_p \E^{2/(p+1)} .
\end{equation}
Indeed $\E$ is nonincreasing, and Jensen in \eqref{Y} would otherwise
force finite-time divergence of $Y$ in the rescaled time variable,
which runs to infinity.

\begin{lemma}\label{escape}
For any compact family of data in $\X$ and any $L<\infty$ there
are $R,C<\infty$ such that all the corresponding solutions satisfy
$|u(x,t)|\le C$ when $|x|\ge R$ and $0\le t<\min(T,L)$.
Consequently each $f\in\B$ has a nonempty compact blow-up set and
the solution stays bounded outside any neighborhood of this set.
\end{lemma}

\begin{proof}
Fix $t_0>0$ small enough for a uniform solution bound through $2t_0$.
At $t_0$, $u$ and $\nabla u$ vanish uniformly at infinity by
compactness and heat smoothing. For centers $x$ going to infinity
and $t_0<S<\min(T,L)$, the initial energy at $t_0$ tends to zero
uniformly. Indeed the scaling factors are bounded and the Gaussian
tails are uniform. By \eqref{energybound} all subsequent values
of $Y$ tend uniformly to zero there.

Suppose instead that values tending to infinity in absolute value
occur at points going to spatial infinity, at times below $\min(T,L)$.
At each such point put $\lambda=|u|^{-1/(2\beta)}$. If some point
of the backward cylinder of radius $\lambda$ and time length
$\lambda^2$ has absolute value larger than twice that at the top
center, move to it and repeat. The sum of the radii and the sum of
their squares are bounded respectively by fixed multiples of the
first radius and its square. For sufficiently large starting values
we stay after $t_0$ and far out in space. The iteration terminates
by boundedness up to the starting time for the individual solution.
At its resulting top $(x,S)$, rescale space by the final $\lambda$,
time by $\lambda^2$ and values by $\lambda^{2\beta}$. On the unit
backward cylinder the rescaled function has absolute value one at
the top center and is bounded by two. Interior heat estimates up to
the top give a fixed small $c>0$ such that its absolute value is
at least $1/2$ on the ball of radius $\sqrt c$ at time $-c$.
Hence $Y$ at $S-c\lambda^2$ about $(x,S)$ has a fixed positive
lower bound, a contradiction. The remaining assertions follow by
compactness and the continuation criterion.
\end{proof}

For a type I solution all $w_a$ are bounded, with uniformly bounded
spatial derivatives through order two at large $s$. This follows
by interior estimates on parabolic cylinders scaled by
$\sqrt{T-t}$ in the original equation. Thus time translates
about a fixed point at $s_j\to\infty$ admit locally convergent
subsequences, including convergence of spatial gradients, and
their limits solve the stationary equation by \eqref{energy}.
The energy of the limit is the terminal energy by Gaussian
dominated convergence.

\begin{lemma}\label{zero}
At a blow-up point of a type I solution, no such limit is zero.
\end{lemma}

\begin{proof}
We detail a smallness test used below. The semigroup $P_h=e^{hA}$
is given by the Gaussian transition $y\mapsto e^{-h/2}y+
(1-e^{-h})^{1/2}z$ with $z$ distributed according to $\mu$,
as follows by differentiation. It is a contraction on $L^2(\mu)$.
For each finite $q\ge2$ and sufficiently large fixed $h$ it maps
$L^2(\mu)$ boundedly into $L^q(\mu)$. Indeed the transition
density relative to $\mu$ at $y$ has squared $L^2(\mu)$ norm
\[
 (1-e^{-2h})^{-n/2}
 \exp\!\left(\frac{e^{-h}|y|^2}{2(1+e^{-h})}\right)
\]
by completing the square. Use Cauchy--Schwarz. The same formula
gives point evaluation at $y=0$ for $h>0$.

For $|w|\le K$ comparison gives
$|w(s+h)|\le e^{C_K h}P_h |w(s)|$. Write
$H(s)=\|w(s)\|_{L^2(\mu)}$ and fix $h$ for $q=2p$.
Starting at $s_0$, the first interval of length $h$ is bounded
in this norm by $C H(s_0)$. For $s\ge s_0+h$ Duhamel gives
\[
 H(s)\le C e^{-\beta(s-s_0)}H(s_0)
       +C\int_{s_0+h}^s e^{-\beta(s-r)}H(r-h)^p\,dr .
\]
Thus $M(s)=\sup_{s_0\le r\le s}e^{\beta(r-s_0)}H(r)$ obeys
$M(s)\le C H(s_0)+C M(s)^p$ by integrability of
$e^{-(p-1)\beta(r-s_0)}$. If $H(s_0)$ is sufficiently small,
continuity gives $M(s)\le 2C H(s_0)$ for all $s$.
Point evaluation after a further fixed delay then bounds the
original solution at the center up to $T$. Smallness with strict
margin persists for all nearby centers at the same starting time,
so the bound holds throughout a neighborhood. A zero limit would
give this smallness by dominated convergence.
\end{proof}

\section{A fixed direction and the lifetime}\label{ordered}

Set $g(x)=e^{-|x|^2}$. On any line $f+\lambda g$, denote the
solution by $u_\lambda$ and its lifetime by $T_\lambda$.
Comparison gives
\begin{equation}\label{interval}
 T_\lambda\ge\min(T_{\lambda_1},T_{\lambda_2})
 \quad\text{if }\lambda_1\le\lambda\le\lambda_2 .
\end{equation}
Indeed a solution bracketed by two others stays bounded up to
each earlier time of common existence.

\begin{lemma}\label{derivative}
On a compact parameter interval, for any fixed $L<\infty$ and any
fixed ball, there is $c>0$ such that on this ball for
$0\le t<\min(T_\lambda,L)$,
\begin{equation}\label{lower}
 z_\lambda:=\partial_\lambda u_\lambda\ \ge\ c|u_\lambda|^p.
\end{equation}
There is no interval of positive length on which $T_\lambda$
is constant and finite.
\end{lemma}

\begin{proof}
The derivative solves
\[
 (z_\lambda)_t=\Delta z_\lambda+p|u_\lambda|^{p-1}z_\lambda,
 \qquad z_\lambda(0)=g,\qquad z_\lambda\ge e^{t\Delta}g>0.
\]
The function $|u_\lambda|^p$ is a subsolution of this linear
equation by convexity and the identity
$(|s|^p)'F(s)=p|s|^{p-1}|s|^p$. For $p<2$ this calculation
holds in distributions by smooth convex approximation on bounded
ranges. Enlarge the ball until Lemma~\ref{escape} bounds the lateral
values uniformly. On the initial face and lateral boundary the
positive heat evolution of $g$ has a uniform positive minimum.
Comparison on each earlier strip proves \eqref{lower}.

If the lifetime were a finite constant on a compact interval,
take an interior parameter $\lambda$ and $\delta>0$ with
$[\lambda-\delta,\lambda+\delta]$ inside that interval. At any
earlier time and fixed point integrate \eqref{lower} to the right
if $u_\lambda>0$ and to the left if $u_\lambda<0$. This gives
\begin{equation}\label{slopebound}
 |u_\lambda|\le [(p-1)c\delta]^{-\beta}.
\end{equation}
Take $L$ above the common lifetime and use the estimate on a ball
containing all potential large values by Lemma~\ref{escape}.
This contradicts blow-up.
\end{proof}

\begin{lemma}\label{borel}
There is a Borel set $\mathcal N_0\subset\B$ meeting every line
parallel to $g$ in a one-dimensional Lebesgue null set, such that
each $f\in\B\setminus\mathcal N_0$ satisfies
\begin{equation}\label{slope}
 T(f+h g)\ge T(f)-C|h|\quad (|h|\le h_*),\qquad
 T(f+h_1g)>T(f)\quad\text{for some } h_1 .
\end{equation}
Here $h_*>0$, $C\ge1$ and $h_1$ may depend on $f$.
\end{lemma}

\begin{proof}
The lifetime is lower semicontinuous. On $\B$, test the first
condition using positive integer $C$, reciprocal integer radii,
and rational displacements. This is Borel. By \eqref{interval}
the same lower bound follows at real displacements in a smaller
interval by bracketing them with rationals and taking limits.
The second condition can likewise be tested at rational points
by lower semicontinuity. Take the exceptional set where either
test fails, restricted to $\B$.

On each line the capped functions $\min(T_\lambda,j)$ for
integers $j\ge1$ have bounded variation on every compact interval
by \eqref{interval}. Indeed on each finite ordered partition they
increase up to a largest value and then decrease. Thus all are
differentiable almost everywhere. At finite life use a cap strictly
above the lifetime to deduce the first condition. Failure of the
second requires a finite absolute maximum, attained at most once
by \eqref{interval} and Lemma~\ref{derivative}.
\end{proof}

\begin{proposition}\label{flat}
For every $f\in\B\setminus\mathcal N_0$, blow-up is of type I
and all blow-up points are flat with a common sign. With that
sign chosen the solution is bounded below until $T$.
\end{proposition}

\begin{proof}
Translate the parameter so $f$ corresponds to zero. By changing
$u_\lambda$ to $-u_{-\lambda}$ if needed, the larger lifetime
in \eqref{slope} occurs to the left. The smaller solution there
exists beyond $T$, so $u=u_0\ge-M$ by comparison with it.
For $t$ close to $T$, take $\delta=(T-t)/(2C)$ in
\eqref{slopebound}. Both endpoint solutions and all intermediate
ones exist at $t$ by \eqref{slope}. Applying the bound in the
confining ball proves type I.

We next prove an upper bound for the parameter derivative at zero,
\begin{equation}\label{zupper}
 0<z(x,t)\le C_1(T-t)^{-\beta-1}.
\end{equation}
For $t$ close to $T$, the larger solution $v=u_\delta$ exists
past $t+(T-t)/4$ and is bounded below by $-M$ there. On
$[0,t]$ the divided difference of $F$ between $u$ and $v$
is at least $F'(u)-pM^{p-1}$, by convexity for $u\ge0$ and
monotonicity for $u<0$. Thus
\[
 v(t)-u(t)\ge\delta e^{-pM^{p-1}t}z(t).
\]
For $\tau=(T-t)/4$ and each spatial point,
$H(s)=(e^{(\tau-s)\Delta}v(t+s))(x)$ satisfies
\[
 H'(s)\ge H(s)_+^p-M^p,\quad 0<s<\tau ,
\]
by Jensen applied to the positive part. Consequently
$H(0)\le C_p(M+\tau^{-\beta})$ by scalar comparison.
Since $u\ge-M$, this proves a bound by $C(T-t)^{-\beta-1}$
for $e^{\tau\Delta}z(t)$. To recover the value at $t$, use
$z(t)\le C e^{\tau\Delta}z(t-\tau)$ by the type I potential
bound. The kernel of length $\tau$ is bounded by a fixed
multiple of the kernel of length $(T-t+\tau)/4$.
The preceding average estimate at $t-\tau$ proves \eqref{zupper}.

At any blow-up point $a$, put $Z=(T-t)^{\beta+1}
z(a+\sqrt{T-t}\,y,t)$ and $w=w_a$. Then
\[
 Z_s=(A-\beta-1+p|w|^{p-1})Z .
\]
By \eqref{lower} and \eqref{zupper}, $Z$ is bounded and
$Z\ge c|w|^p$ on any fixed rescaled ball at sufficiently
late times, with $c$ independent of this ball by using a fixed
physical ball about $a$. For any $s_j\to\infty$, time translates
admit a subsequence converging locally to a stationary $W\ge0$
and a bounded entire solution $Z_\infty$ of the limiting linear
equation dominating $cW^p$. This uses interior parabolic estimates,
the lower bound on $u$, and \eqref{energy}.

If $W$ is nonconstant, it is positive by the strong maximum
principle. Testing the stationary equation with $W$ gives
\[
 \langle W,(A-\beta-1+pW^{p-1})W\rangle_{L^2(\mu)}
   =(p-1)\int W^{p+1}\dy-\int W^2\dy
   =(p-1)\int|\nabla W|^2\dy>0.
\]
Cutting off $W$ on a sufficiently large ball preserves strict
positivity by boundedness of $W$ and its gradient. The top
Dirichlet eigenvalue there is therefore positive, with positive
first eigenfunction. At rescaled time zero $Z_\infty$ dominates a
positive multiple of this eigenfunction. Comparison on the ball
with its exponentially growing evolution contradicts boundedness.
Only constants remain, and Lemma~\ref{zero} excludes zero.
Thus $w_a\to\kappa$ locally uniformly at every blow-up point.
\end{proof}

\section{The quadratic profile}\label{quadratic}

We give the reduction to \eqref{rank} because the comparison
argument will use its error in a Gaussian norm stronger than $L^2$.
In this section the norms are Gaussian unless otherwise indicated.
The Hermite spaces of degrees $j$ diagonalize $A$ with eigenvalues
$-j/2$. This follows by orthogonalizing polynomials by degree,
since $A$ is symmetric and acts on the top term by $-j/2$.
Polynomials are dense, for instance by uniqueness of the Fourier
transform applied to a Gaussian density times a function orthogonal
to every polynomial, whose transform is entire with all derivatives
zero at the origin. The quadratic space consists of the $h_B$ with
$B$ symmetric and
\[
 \langle h_B,h_C\rangle=8\tr(BC),\qquad
 \operatorname{proj}_2(h_B h_C)=4h_{BC+CB}.
\]
For the second formula diagonalize $B$ and use independence and
the second, fourth and sixth moments $2,12,120$ of a coordinate.
Equivalently, for $B=C$ the cross terms between distinct centered
diagonal quadratics are of degree four and the quadratic part of
$(y_i^2-2)^2$ is $8(y_i^2-2)$. Polarization gives the formula.

At a flat point choose the sign so $w\to\kappa$ and put $v=w-\kappa$.
Then
\begin{equation}\label{nonlinear}
 v_s=(A+1)v+N(v),\qquad
 |N(v)|\le C|v|^2,\qquad
 |N(v)-p v^2/(2\kappa)|\le C|v|^3.
\end{equation}
These are Taylor estimates near the positive constant and follow
on the rest of the bounded range by enlarging $C$. No higher
regularity of $F$ at zero is needed. Put $h_{B(s)}=\operatorname{proj}_2v(s)$.
Fix $0<\delta<1/8$ and a large $s_0$ and set
\[
 H(s)=\|v(s)\|_2,\quad
 \alpha(s)=\sup_{t\ge s_0}e^{-\delta|t-s|}H(t),\qquad
 r_s=s-s_0 .
\]
By dominated convergence $H(s)\to0$. Comparison with the Mehler
semigroup as in Lemma~\ref{zero}, applied to $v$ with bounded
linear potential, gives $\|v(s)\|_{16}\le C\alpha(s)$ once
$s\ge s_0+h$ for a fixed $h$. In particular
$\|N(v(s))\|_2\le C\alpha(s)^2$ there.

For $s\ge s_0+h$, projecting \eqref{nonlinear} gives
\begin{equation}\label{envelope}
 \|v(s)-h_{B(s)}\|_2\le C\alpha(s)^2+C e^{-r_s/2},
 \qquad |B'(s)|\le C\alpha(s)^2 .
\end{equation}
Indeed integrate the degrees zero and one backwards from infinity,
where the solution is bounded, and the degrees at least three
forwards from $s_0+h$. The spectral gaps are at least $1/2$ and
$\alpha(t)\le e^{\delta|t-s|}\alpha(s)$. We use the Frobenius norm
on matrices. The constants here can be fixed independently of
large $s_0$ for the given type I bound.

We claim
\begin{equation}\label{close}
 \alpha(s)\le C|B(s)|+C e^{-\delta r_s},\qquad s\ge s_0+h .
\end{equation}
In bounding $e^{-\delta|t-s|}H(t)$ the initial interval $t\le s_0+h$
costs $O(e^{-\delta r_s})$. For later $t$ use \eqref{envelope}
and replace $B(t)$ by $B(s)$. The weighted cost of the change is
at most
\[
 C e^{-\delta|t-s|}\left|\int_s^t\alpha(\tau)^2\,d\tau\right|
 \le (C/\delta)\big(\sup_{r\ge s_0}H(r)\big)\alpha(s).
\]
The weighted quadratic error at $t$ obeys the same bound. Absorb
these terms after increasing $s_0$.

By the quadratic projection formula we deduce
\begin{equation}\label{riccati}
 B'=\nu B^2+O(|B|^3+e^{-\delta r_s}),\qquad \nu=4p/\kappa.
\end{equation}
Indeed against a fixed quadratic test $P_2$ the difference between
$v^2$ and $h_B^2$ costs at most
$\|v-h_B\|_2\|P_2(v+h_B)\|_2$. The Taylor remainder costs
$C\|v\|_6^3$. Use \eqref{envelope} and \eqref{close}.

Let $R=|B|$. The trace of \eqref{riccati} gives
$(\tr B)'\ge \nu R^2/2-C e^{-\delta r_s}$ for late times.
As $B\to0$, this proves $L(s):=\int_s^\infty R(t)^2\dt<\infty$
and $\nu L(s)/2\le\sqrt n R(s)+C e^{-\delta r_s}$. Integrating
\eqref{riccati} also gives $R(s)\le C(L(s)+e^{-\delta r_s})$.
Thus $L'\le-c L^2+C e^{-2\delta r_s}$. Comparison with
a sufficiently large multiple of $(1+r_s)^{-1}$ yields
$L(s)=O(1/s)$ and $R(s)=O(1/s)$.

In time $\tau=\log s$ the bounded symmetric matrix $D=-\nu s B$
satisfies $D_\tau=D-D^2+O(e^{-\tau})$. Its ordered eigenvalues
are locally Lipschitz and obey the corresponding scalar equations
almost everywhere. Indeed compare $D(\tau+h)$ to
$D(\tau)+h(D-D^2)$ by the min-max principle and note that the
scalar update preserves order on the bounded range for small $h$.
Each eigenvalue tends to zero or one, since on any compact interval
avoiding both zeros the derivative eventually has a fixed sign
bounded away from zero there. Such an interval can be crossed only
in one direction, and the eigenvalue cannot stay in it indefinitely.
The spectral projection onto the cluster near one converges. In
the contour formula around one the derivative of the projection
in the commuting direction $D-D^2$ vanishes, since that direction
leaves the eigenspaces fixed. The remaining derivative is
$O(e^{-\tau})$ by the uniform spectral gap between clusters.
This proves $D\to P$ for an orthogonal projection $P$.

Equations \eqref{envelope} and \eqref{close} give \eqref{rank}
in $L^2$. The $L^8$ conclusion follows by interpolation with the
$O(1/s)$ bound in $L^{16}$. For $H^1$ use the time-one Duhamel
formula on the complement of the degree-two space. The Hermite
expansion gives the $L^2$ to $H^1$ bound $C h^{-1/2}$ for
$e^{h(A+1)}$, $0<h\le1$, since the gradient form is $-A$.
The source is $O(s^{-2})$ in $L^2$, so this complement is
$O(s^{-2})$ in $H^1$ as well.

\section{Comparing centered solutions}\label{comparison}

Fix $k$ and the nullities in Theorem~\ref{dimension}. For a tuple
$(f,T,a_1,\ldots,a_k)$ satisfying its hypotheses compare the
$k$ profiles, with prescribed signs chosen to give limit $\kappa$.
Work in the direct sum $\mathcal H=L^2(\mu)^k$.
Fix a common bound $K$ for the absolute values of the profiles,
a large starting time $s_0$ and orthogonal projections $P_i$ of
the indicated ranks. We consider a piece of tuples for which,
for all $s\ge s_0$, the signed profiles $w_i$ have this bound and
\begin{equation}\label{piece}
 \left\|w_i(s)-\kappa+\frac{\kappa}{4ps}h_{P_i}\right\|_{8}
        \le \eta/s .
\end{equation}
Here $\eta>0$ will be small and $s_0$ sufficiently large depending
on the bound and $\eta$. The $P_i$ are fixed approximations to the
limiting projections. All tuples occur in countably many such
pieces by \eqref{rank}, finite nets of projections at each rank,
and integer choices of bounds and starting times. We can increase
$s_0$ arbitrarily for each tuple. This will also ensure separation
of its centers at that scale.

For two tuples from one piece write $b=w-\widetilde w$ in the direct
sum. Even though their centers and terminal times may differ, one has
\[
 b_s=(A+1)b+V b
\]
where $V$ acts diagonally by the divided differences of $F$ minus
$F'(\kappa)$, with derivatives on the diagonal. Each multiplier is
bounded by $C_K$ and
\begin{equation}\label{potential}
 \left\|V_i+\frac{h_{P_i}}{4s}\right\|_{4}
          \le C\eta/s+C_K/s^2 .
\end{equation}
Indeed the divided difference at $\kappa+v,\kappa+\widetilde v$
equals $F'(\kappa)+p(v+\widetilde v)/(2\kappa)$ up to an error
bounded by $C_K(|v|^2+|\widetilde v|^2)$. Away from a neighborhood
of $(0,0)$ in the two deviations this follows from boundedness.
Use \eqref{piece}.

Split $\mathcal H$ into four mutually orthogonal subspaces, writing
$U,D,M,S$ also for the norms of the corresponding projections of $b$.
\begin{itemize}
 \item $U$ consists of degrees zero and one.
 \item $D$ consists of the quadratics $h_{B_i}$ with
 $B_i=(I-P_i)B_i(I-P_i)$.
 \item $M$ is the remaining quadratic subspace.
 \item $S$ consists of degrees at least three.
\end{itemize}
Set $X_0^2=U^2+D^2$. The dimension of $U\oplus D$ is $m$
from Theorem~\ref{dimension}.

\begin{lemma}\label{cone}
After choosing $\eta$ small and $s_0$ large, for any two tuples
in the piece,
\[
 X_0(s_0)^2\le M(s_0)^2+S(s_0)^2 .
\]
\end{lemma}

\begin{proof}
By Section~\ref{quadratic}, multiplication by $-h_{P_i}/4$
compressed to degree two acts by $B_i\mapsto-(P_i B_i+B_i P_i)$.
It vanishes on $D$ and has eigenvalues at most $-1$ on $M$.
Multiplication by $V$ from any fixed finite range of Hermite degrees
into $\mathcal H$ costs $O(1/s)$ by \eqref{potential} and H\"older.
The implied constant may depend on that range.
On $S$, the quadratic form of $A+1+V$ is at most $-c$ on the unit
sphere for large $s$. Indeed split at a fixed degree $N$ with
$N/2>3+\|V\|_\infty$ uniformly. On degrees above $N$ the spectral
gap absorbs the bounded multiplier. On degrees $3$ through $N$
the multiplier and the cross term cost $O_N(1/s)$.
All estimates are uniform in the choices of the $P_i$.

For arbitrarily small $\theta>0$, by choosing $\eta$ sufficiently
small and $s_0$ sufficiently large these bounds give
\begin{align*}
 \tfrac12(X_0^2)'&\ge cU^2-\tfrac\theta s(X_0^2+M^2)
                        -\tfrac C s X_0 S,\\
 \tfrac12(M^2)'&\le -(1-\theta)M^2/s+\theta D^2/s
                       +\tfrac C s(MU+MS),\\
 \tfrac12(S^2)'&\le -c S^2+\tfrac C s(X_0+M)S .
\end{align*}
For the first line, $A+1$ on $U$ gives at least $1/2$.
Terms mixing $U$ with $D$ or $M$ cost a small fixed multiple
of $U^2$ plus $O((D^2+M^2)/s^2)$. The remaining couplings
between $D$ and $M$ use the small error in \eqref{potential}.
These form computations are justified by Gaussian integration by
parts using the type I derivative bounds.

Subtract the last two lines from the first. Absorb $CMU/s$
by $cU^2/2+C'M^2/s^2$ and the terms with $S$ by
$cS^2/2+C'(X_0^2+M^2)/s^2$. Taking $s_0$ still larger gives,
for $H=X_0^2-M^2-S^2$,
\[
 \tfrac12 H'\ge -3\theta X_0^2/s+M^2/(2s)+cS^2/2 .
\]
Thus $H'\ge-H/s$ for $0<\theta<1/6$ and large $s_0$.
If $H(s_0)>0$, then $H(s)\ge H(s_0)s_0/s$, contradicting
$\|b(s)\|_{\mathcal H}=O(1/s)$ from \eqref{piece}.
\end{proof}

\section{The pullback to initial data}\label{pullback}

We prove the covering in Theorem~\ref{dimension}. The time $s_0$,
the signs and approximate projections are fixed on a piece.
For $(f,b)$ with $b=(a_1,\ldots,a_k,T)\in\R^{kn+1}$ and
$0<t_*=T-e^{-s_0}<T(f)$ let
\[
 \Psi_i(f,b)(y)=\sigma_i e^{-\beta s_0}
          u_f(a_i+e^{-s_0/2}y,t_*).
\]
On this open set $\Psi$ is $C^1$ into $\mathcal H$ by positive-time
smoothing and the solution properties in Section~\ref{prelim}.
For variations in $f$ the derivative is given by the linearized
heat evolution up to $t_*$, followed by the displayed evaluations
with the same signs and amplitude. The condition $T=T(f)$ holds
on the piece only. In differentiating $\Psi$ the time $T$ is
an independent parameter.

\begin{lemma}\label{range}
At each such tuple the range of the linearized evolution at $t_*$
from $\X$ is dense in $L^2(\omega\dx)$, where $\omega$ is the sum
of the $k$ Gaussian densities obtained by pushing $\mu$ forward
under $y\mapsto a_i+e^{-s_0/2}y$.
\end{lemma}

\begin{proof}
If $\varphi$ annihilates that range in $L^2(\omega\dx)$, then
$\varphi\omega\in L^2(\dx)$ since $\omega$ is bounded. Backward
adjoint evolution from this terminal density yields zero at time
zero, by testing against compactly supported smooth initial data.
The duality identity follows by integration by parts, or by iteration
of the heat integral for the bounded potential. Reversing time,
it suffices to show that an $L^2$ solution of $y_t=\Delta y+Vy$
with bounded $V$ cannot vanish at a later time unless initially zero.
Where the norm is positive, define
$N=\|\nabla y\|_2^2/\|y\|_2^2$ in Lebesgue norms. Then
\[
 N'=\frac{-2\|\Delta y+Ny\|_2^2
             -2\langle \Delta y+Ny,Vy\rangle}{\|y\|_2^2}
       \le \tfrac12\|V\|_\infty^2,\qquad
 (\log\|y\|_2^2)'\ge-2N-2\|V\|_\infty .
\]
These identities and bounds hold almost everywhere starting at a
positive regular time. Indeed $Vy$ is in space-time $L^2$ on
finite intervals, the elementary heat energy inequality gives
$\nabla y$ in space-time $L^2$, and starting at almost any positive
time, testing with $-\Delta y$ gives $\Delta y,y_t$ in space-time
$L^2$. Fourier truncation justifies these tests and the derivative
of the Dirichlet integral. If the initial norm is nonzero start
before the first zero and integrate the two bounds to contradict
vanishing. Hence $\varphi\omega=0$, proving density.
\end{proof}

Let $\mathcal P$ denote projection onto $U\oplus D$.
Each piece in Section~\ref{comparison} can be restricted to tuples
with
\begin{equation}\label{separated}
 e^{s_0/2}|a_i-a_j|\ge R_0\qquad(i\ne j)
\end{equation}
for a sufficiently large fixed $R_0$ depending on the finite list
of basis elements below. This still gives a countable cover by
allowing larger integer $s_0$ for each tuple.

Choose an orthonormal basis of $\ran\mathcal P$ with each vector
in a single component. For any tuple in this restricted piece we can
find $m$ initial directions whose images under $D_f\Psi$ approximate
these basis vectors, each to within $1/(10\sqrt m)$ in $\mathcal H$.
Indeed first truncate each polynomial in a large rescaled ball, with
arbitrarily small Gaussian error. Pull it back to the physical ball
about its center, undoing the sign and amplitude. In the other
components its rescaled evaluations are translates of that compact
function up to sign and have arbitrarily small Gaussian norms by
\eqref{separated}. This fixes a sufficient $R_0$. Now use
Lemma~\ref{range} to approximate the physical function in the common
weighted norm to the remaining tolerance. This works although all
components use a single evolving function.

Let $L:\R^m\to\X$ have these directions as columns and let
$J:\R^m\to\mathcal H$ have the orthonormal basis as columns.
Then $\|D_f\Psi L-J\|<1/10$ in Euclidean input coordinates.
In particular $L$ is injective. Split $\X=X'\oplus E$ with
$E=L\R^m$ and a bounded projection onto this finite-dimensional
space. On a sufficiently small convex neighborhood of the tuple,
\[
 \|D_f\Psi L-J\|<1/5,\qquad \|D\Psi\|\le C
\]
for these fixed choices. Take two members of the piece there,
writing their data and parameter differences as $\delta x'+L\delta z$
and $\delta b$. Integrating along the joining segment in the open
domain of $\Psi$ gives
\[
 \|\delta\Psi-J\delta z\|_{\mathcal H}
 \le |\delta z|/5+C(\|\delta x'\|_\infty+|\delta b|).
\]
By Lemma~\ref{cone},
$\|\mathcal P\delta\Psi\|\le\|(\Id-\mathcal P)\delta\Psi\|$.
As $J$ has range in $\ran\mathcal P$, the last two inequalities give
\[
 |\delta z|\le 2|\delta z|/5+2C(\|\delta x'\|_\infty+|\delta b|).
\]
Thus the $E$ coordinate is a Lipschitz function of the other
coordinates on this piece of the neighborhood.

Separability gives a countable subcover on each piece. Extend the
scalar coordinate functions to the whole product by the Lipschitz
extension formula $\inf_y (h(y)+C\,\mathrm{dist}(\cdot,y))$,
with $C$ a Lipschitz constant for $h$. Restrict $b$ to successive
compact boxes. Each resulting image in \eqref{image} is closed,
since the complement coordinate is recovered by continuous
projection and the real parameters have convergent subsequences.
Its intersection with any translate of $E$ is a Lipschitz image
of a box in $\R^{kn+1}$, with the complement coordinate fixed.
This finishes the proof of Theorem~\ref{dimension}.

\section{Prevalence, density and openness}

Let $\mathcal N_1$ be the union of the covers from
Theorem~\ref{dimension} for $k=1$ with $d_1\ge1$ and for $k=2$
with all nullities. In each case $m>kn+1$. Thus each closed set
in this countable union intersects every translate of its associated
plane in a set of Lebesgue measure zero on that plane. By
Proposition~\ref{flat} and Lemma~\ref{escape},
\[
 \B\setminus\G\ \subset\ \mathcal N_0\cup\mathcal N_1 .
\]
Indeed outside $\mathcal N_0$ every blow-up point is flat, and
outside $\mathcal N_1$ there cannot be two or a rank deficiency.

For each closed set take an independent random vector uniform on
a ball in the corresponding finite-dimensional plane, and take one
additional independent uniform interval on the line through $g$ for
$\mathcal N_0$. Choose positive radii summing to less than $\eps$
in the ambient norm. The sum is supported on a compact set as a
uniformly convergent series on the product of the compact balls.
Conditioning on all but the corresponding summand shows that the
sum gives zero mass to every translate of each of our Borel sets.
This proves the measure assertion.

We need an interior blow-up criterion to obtain relative density
even at the boundary of $\B$.

\begin{lemma}\label{interior}
Suppose $f\in\B$ gives type I blow-up, $u_f$ is bounded below,
and $w_a\to\kappa$ locally uniformly at one point.
Then $f$ is interior to $\B$ and the lifetime is continuous at $f$.
The same conclusion holds after changing sign.
\end{lemma}

\begin{proof}
Write $T=T(f)$ and take $t_0=T-h$ with $h>0$ small. Rescale space
about $a$ by $\sqrt h$, time forward from $t_0$ by $h$, and values
by $h^\beta$. The initial rescaled function tends locally to $\kappa$
and is uniformly bounded by type I. Hence its heat average at zero
at duration two tends to $\kappa$. Its negative part is bounded by
$M h^\beta$ for some fixed $M\ge1$. For each fixed sufficiently
small $h$, all nearby data give solutions through $t_0$ and
rescaled functions there with negative part bounded by $2M h^\beta$
and heat average above a fixed $a_*>2^{-\beta}\kappa$, by taking
$a_*<\kappa$.

If such a solution survives more than two rescaled time units,
scalar comparison bounds its negative part during this period by
$4M h^\beta$ for small $h$. The heat average with remaining
duration $2-s$ then satisfies
$H'\ge H_+^p-(4M h^\beta)^p$ as in Proposition~\ref{flat}.
The integral
\[
 \int_{a_*}^{\infty}\frac{dz}{z^p-(4M h^\beta)^p}
 \longrightarrow \frac{a_*^{1-p}}{p-1}<2
\]
contradicts such survival. Thus the nearby lifetimes are at most
$T+h$. Since $h$ may be arbitrarily small, lower semicontinuity
gives the assertion.
\end{proof}

Given any $f\in\B$, there are arbitrarily close parameters on its
$g$ line with finite lifetime outside $\mathcal N_0$.
Indeed strict superlevels of the lifetime are intervals, so at least
one side of zero has lifetime at most $T(f)$ throughout. Apply
Lemma~\ref{borel}. By Proposition~\ref{flat} and
Lemma~\ref{interior}, the resulting data are interior to $\B$.
The measure assertion with arbitrarily small radii then gives
elements of $\G$ arbitrarily close to them. This proves density.

Finally let $f\in\G$, with the positive orientation and center
translated to zero. The hypotheses (a1)--(a6) of
Harada \cite[Theorem 2]{Harada} hold. Finite-time blow-up (a1), the lower
bound (a3) and the type I bound (a4) follow from the definition of $\G$.
Lemma~\ref{escape} and the uniqueness of the blow-up point give
boundedness outside every ball about zero, which is (a2). The expansion
(a6) is \eqref{full}, and it implies the convergence (a5). Indeed, with the
normalized quadratic Hermite functions $H_{2,jj}$ and the constant $c_p$
of that theorem, $H_{2,jj}/c_p$ equals
$\kappa(y_j^2-2)/(4p)$ after canceling the normalization constants
(see \cite[(4.63)]{Harada}).
Changing the Gaussian measure by a constant does not affect the
little-oh estimate. Harada gives finite-time blow-up with a common
type I bound in a neighborhood, a unique center with rescaling
converging to $\kappa$ in Gaussian $L^2$, and the full expansion
there in Gaussian $H^1$.

We check that this center exhausts the blow-up set. Take any
sequence $f_j\to f$ with $T_j=T(f_j)$. By Lemma~\ref{interior},
$T_j\to T$. There is a common lower bound for $u_{f_j}$ up to
$T_j$ for all large $j$. Indeed choose a fixed late time at which
the base solution is bounded below by $-M$, where $M$ bounds
its negative part throughout. Start scalar comparison there from
$-M-1$ for the nearby solutions, with the time so late that this
scalar solution remains bounded beyond all the $T_j$ in the tail.
Before that time use continuous dependence.

Suppose extra blow-up centers $a_j$ exist along a subsequence.
By Lemma~\ref{escape} applied to the converging family and a common
finite horizon, we may assume $a_j\to a$. Denote the limiting
energy at a center by $\Theta$. By monotonicity,
\[
 \limsup_{j\to\infty}\Theta(f_j,a_j)\le\Theta(f,a).
\]
Indeed first bound the left energies at any fixed physical time
strictly between zero and $T$, use continuous dependence including
gradients and the convergence of center and terminal time, then
let the fixed time increase to $T$. The right side is zero or
$\E(\kappa)$ by regularity away from the unique point and
\eqref{full}, using the uniform bound.

Every tangent profile at $a_j$ is a bounded stationary solution
of \eqref{rescaled}, nonnegative by the lower bound, nonzero by
Lemma~\ref{zero}, hence positive. The common type I bound gives
one upper bound for all these profiles. For $n\le2$ or
$p\le(n+2)/(n-2)$ when $n\ge3$, the only such profile is
$\kappa$ by \cite[Theorem 2.6]{WWW}. In the remaining range
\cite[Theorem 1.3]{WWW}, with a bound strictly above both $\kappa$
and the common type I constant, gives a uniform positive energy
gap above $\E(\kappa)$ for every nonconstant profile. The preceding
limsup excludes such profiles for all sufficiently large $j$.
Thus rescalings at these additional points also tend to $\kappa$
in Gaussian $L^2$, contradicting uniqueness in Harada's theorem.
The common lower bound and the full expansion at the sole center
give membership in $\G$. This proves openness and completes
Theorem~\ref{main}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{99}
\bibitem{C}
J.~P.~R.~Christensen, \emph{On sets of Haar measure zero in abelian
Polish groups}, Israel J. Math. \textbf{13} (1972), 255--260.
\bibitem{FK}
S.~Filippas and R.~V.~Kohn, \emph{Refined asymptotics for the blowup of
$u_t-\Delta u=u^p$}, Comm. Pure Appl. Math. \textbf{45} (1992), 821--869.
\bibitem{GK}
Y.~Giga and R.~V.~Kohn, \emph{Asymptotically self-similar blow-up of
semilinear heat equations}, Comm. Pure Appl. Math. \textbf{38} (1985),
297--319.
\bibitem{Harada}
J.~Harada, \emph{Stability of nondegenerate ODE type blowup for the
Fujita type heat equation},
\href{https://arxiv.org/abs/2406.14218v1}{arXiv:2406.14218v1} (2024).
\bibitem{HV}
M.~A.~Herrero and J.~J.~L.~Vel\'azquez, \emph{Generic behaviour of
one-dimensional blow up patterns}, Ann. Scuola Norm. Sup. Pisa Cl.
Sci. (4) \textbf{19} (1992), 381--450.
\bibitem{HSY}
B.~R.~Hunt, T.~Sauer and J.~A.~Yorke, \emph{Prevalence: a
translation-invariant ``almost every'' on infinite-dimensional spaces},
Bull. Amer. Math. Soc. (N.S.) \textbf{27} (1992), 217--238.
\bibitem{MNZ}
F.~Mahmoudi, N.~Nouaili and H.~Zaag, \emph{Construction of a stable
periodic solution to a semilinear heat equation with a prescribed
profile}, Nonlinear Anal. \textbf{131} (2016), 300--324. The page
number in the text is that of
\href{https://arxiv.org/abs/1506.07708v2}{arXiv:1506.07708v2}.
\bibitem{MM}
H.~Matano and F.~Merle, \emph{Threshold and generic type I behaviors for
a supercritical nonlinear heat equation}, J. Funct. Anal. \textbf{261}
(2011), 716--748.
\bibitem{V}
J.~J.~L.~Vel\'azquez, \emph{Classification of singularities for blowing
up solutions in higher dimensions}, Trans. Amer. Math. Soc. \textbf{338}
(1993), 441--464.
\bibitem{WWW}
K.~Wang, J.~Wei and K.~Wu, \emph{F-stability, entropy and energy gap
for supercritical Fujita equation}, J. Reine Angew. Math. (2025),
\href{https://doi.org/10.1515/crelle-2025-0004}{doi:10.1515/crelle-2025-0004}.
The numbers in the text are those of
\href{https://arxiv.org/abs/2407.20035v1}{arXiv:2407.20035v1}.
\end{thebibliography}
\end{document}